\documentclass[11pt,a4paper]{article}
\usepackage[width=162mm,height=245mm,centering,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxtext,newpxmath,microtype}
\usepackage{enumitem,caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{xcolor}
\definecolor{ink}{HTML}{1E435B}
\definecolor{blue}{HTML}{21698A}
\usepackage[colorlinks=true,citecolor=blue,urlcolor=blue,linkcolor=ink]{hyperref}
\hypersetup{pdftitle={QMA-completeness of unweighted Quantum Max-Cut},pdfauthor={Dmitry Grinko}}
\usepackage{bookmark}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\makeatletter
\renewcommand\section{\@secpenalty=-300 \@startsection{section}{1}{\z@}{-3ex \@plus -.8ex \@minus -.2ex}{1.6ex \@plus .2ex}{\normalfont\Large\bfseries}}
\renewcommand\subsection{\@secpenalty=-300 \@startsection{subsection}{2}{\z@}{-2.6ex \@plus -.8ex \@minus -.2ex}{1.1ex \@plus .2ex}{\normalfont\large\bfseries}}
\renewcommand\paragraph{\@secpenalty=0 \@startsection{paragraph}{4}{\z@}{2ex \@plus .6ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{8.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{7pt plus 2pt minus 2pt}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\id}{I}
\newcommand{\sig}{\boldsymbol{\sigma}}
\newcommand{\Sig}{\boldsymbol{\Sigma}}
\newcommand{\Emin}{\lambda_{\min}}
\newcommand{\OPT}{\operatorname{QMC}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\QMA}{\mathsf{QMA}}
\newcommand{\BQP}{\mathsf{BQP}}
\newcommand{\StoqMA}{\mathsf{StoqMA}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\tow}{\Theta}
\newcommand{\M}{\mathcal M}
\newcommand{\G}{\mathcal G}
\newcommand{\q}{\mathbf q}
\newcommand{\J}{\mathbf J}
\newcommand{\eps}{\varepsilon}
\newcommand{\tyes}{t_{\rm yes}}
\newcommand{\tno}{t_{\rm no}}
\newcommand{\Eyes}{E_{\rm yes}}
\newcommand{\Eno}{E_{\rm no}}
\newcommand{\step}[1]{\par\vspace{6pt plus 1.5pt minus 1pt}\noindent\emph{#1}\enspace}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\title{QMA-completeness of unweighted Quantum Max-Cut}
\author{Communicated by Dmitry Grinko}
\date{23 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
\begin{center}
  {\LARGE\bfseries\@title\par}
  \vspace{8pt}
  {\large\@author\par}
  \vspace{5pt}
  {\small\@date\par}
\end{center}}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
Quantum Max-Cut asks for the largest total singlet probability that a single quantum state can achieve on the edges of a graph.
Equivalently, it asks for the ground-state energy of the spin-\(1/2\) antiferromagnetic Heisenberg model on this graph.
We prove that the unweighted problem on simple \(N\)-vertex graphs is \(\QMA\)-complete at additive promise gap \(1/(14N)\), even for triangle-free graphs supplied with a proper three-coloring.
This answers a~question~of~Gharibian.
\end{abstract}

\section{Introduction}

Max-Cut asks for a partition of the vertices of a graph that cuts as many edges as possible.
It is NP-complete even on simple graphs without weights~\cite{GJS}, so the shape of a graph alone can encode any problem in NP.
Quantum Max-Cut~\cite{GP} is the analogous problem for quantum states.
We place a qubit on every vertex and ask how close the two qubits of every edge can come to a singlet, the maximally entangled state of two opposite spins.
In physics, this is the ground-state problem of the spin-\(1/2\) antiferromagnetic Heisenberg model, a standard model of magnetism.

The quantum analogue of NP is the class \(\QMA\).
It contains the problems whose solutions a quantum computer can verify in polynomial time with the help of a quantum witness.
Quantum Max-Cut is known to be \(\QMA\)-complete if the strength of the interaction may vary from edge to edge~\cite{PM}.
In the simplest model of a magnet, however, all neighboring spins interact with the same strength.
Can the geometry of the graph alone still encode \(\QMA\)?
Gharibian posed this question explicitly~\cite[Open Question~3.2]{Gharibian}.

\paragraph{The problem.}
Let \(G=(V,E)\) be a simple graph with a qubit on every vertex, and write \(\sig_i=(X_i,Y_i,Z_i)\) for the Pauli operators on qubit \(i\).
On a pair of qubits, the Heisenberg exchange and the projectors onto the singlet and the triplet space are
\begin{equation}\label{eq:heis}
 h_{ij}=\sig_i\cdot\sig_j=X_iX_j+Y_iY_j+Z_iZ_j,\qquad
 \Pi^-_{ij}=\frac{\id-h_{ij}}4,\qquad
 \Pi^+_{ij}=\frac{3\id+h_{ij}}4 .
\end{equation}
The exchange has eigenvalue \(-3\) on the singlet \((\ket{01}-\ket{10})/\sqrt2\) and eigenvalue \(+1\) on the three-dimensional triplet space orthogonal to it.
The Quantum Max-Cut value of \(G\) is the largest total singlet probability that one state can achieve:
\begin{equation}\label{eq:qmc}
 \OPT(G)=\max_{\norm{\phi}=1}\ \sum_{ij\in E}\bra\phi\Pi^-_{ij}\ket\phi
        =\frac{|E|-\Emin(H_G)}4,
 \qquad H_G=\sum_{ij\in E}h_{ij}.
\end{equation}
Computing \(\OPT(G)\) means computing the smallest eigenvalue \(\Emin(H_G)\), the ground-state energy.

A small example shows what is quantum about this problem.
A singlet earns \(1\) on its edge, but then neither of its qubits can be entangled with anything else.
Two edges that share a vertex therefore compete, and their best total is \(3/2\) rather than \(2\) (Lemma~\ref{lem:path}).

\paragraph{Why weights are hard to remove.}
Kempe, Kitaev, and Regev proved that estimating the ground-state energy is \(\QMA\)-complete already for two-local Hamiltonians~\cite{KKR}.
Cubitt and Montanaro classified the complexity of two-qubit interactions with arbitrary weights~\cite{CM}, and Piddock and Montanaro showed that nonnegative weights suffice for the Heisenberg exchange~\cite[Theorem~2(i)]{PM}.
Our task is to remove these weights.

In classical Max-Cut this is easy.
We can replace an edge of weight two by two disjoint paths of length three between the same endpoints.
If the endpoints lie on different sides of the cut, all six new edges can be cut, and otherwise at most four.
The two paths thus reproduce the edge of weight two up to a constant, whatever the rest of the graph does.

In the quantum problem this replacement fails, because entanglement is monogamous.
Paths that meet at a qubit compete for entanglement with it, so we cannot optimize them independently.
The weighted hardness proofs avoid this problem by pinning their auxiliary qubits with strong interactions~\cite{PM,KKR}, but a simple graph with unit weights offers none.

\paragraph{Recent developments.}
Three developments make the unweighted problem timely.
First, Piddock proved that the problem is NP-hard~\cite[Theorem~1]{Piddock}.

Second, the structure of the graph matters.
Bipartite instances lie in the presumably smaller class \(\StoqMA\)~\cite{PM,CM}, and two recent preprints give polynomial-time quantum algorithms for them~\cite{RT,BGLW}.

Third, Hecker proved \(\QMA\)-completeness for Hamiltonians that repeat a single two-qubit projector without weights~\cite[Corollary~62]{Hecker}.
This projector is not symmetric under swapping its two qubits.
Hecker left the swap-symmetric case open and named unweighted Quantum Max-Cut as an example~\cite[pp.~103--104]{Hecker}.

All three lines of work lead to the same question.
\begin{center}
\textit{Is Quantum Max-Cut still \(\QMA\)-hard when every edge has weight one?}
\end{center}

\paragraph{Main result.}
We answer this question of Gharibian in the affirmative, even for triangle-free graphs.

\begin{theorem}[Unweighted Quantum Max-Cut]\label{thm:main}
Let \(p\) be a positive polynomial, and consider the following promise problem.
Given an explicitly listed simple graph \(G\) on \(N\ge1\) vertices and rational thresholds \(\tno<\tyes\) with \(\tyes-\tno\ge1/p(N)\), distinguish
\[
  \text{\rm YES:}\quad \OPT(G)\ge\tyes
  \qquad\text{from}\qquad
  \text{\rm NO:}\quad \OPT(G)\le\tno.
\]
This promise problem lies in \(\QMA\) for every positive polynomial \(p\), and it is \(\QMA\)-hard under deterministic polynomial-time many-one reductions already for \(p(N)=14N\).
Hardness holds even when \(G\) is triangle-free and a proper three-coloring of \(G\) is given as part of the input.
\end{theorem}

The theorem has two consequences.
First, three colors cannot be replaced by two unless \(\QMA=\BQP\), because of the algorithms for bipartite graphs mentioned above.
Second, a swap-symmetric interaction does suffice in Hecker's question.
Indeed, the triplet projector \(\Pi^+_{ij}\) is swap-symmetric, and the smallest eigenvalue of \(\sum_{ij\in E}\Pi^+_{ij}\) is \(|E|-\OPT(G)\).

The theorem also has two limitations.
First, the promise gap refers to the total value in~\eqref{eq:qmc}, not to the value per edge.
Second, the maximum degree of our graphs grows with \(N\).

\pagebreak[3]
\paragraph{Proof idea.}
We reduce from the weighted problem of Piddock and Montanaro~\cite{PM}.
After rescaling and rounding, its weights are integers, and an edge of weight \(k\) is the same as \(k\) parallel edges of weight one.
We replace each of these parallel edges by a separate gadget that induces a \emph{weak} interaction between two qubits.
Weak interactions add up: several gadgets between the same qubits act like one stronger edge, up to a small error.

\step{Step 1: a weak interaction from unit weights.}
Consider the complete bipartite graph \(K_{s,s}\).
In its ground state, the spins on each side are aligned, and the two sides point in opposite directions.
An external qubit that is attached to a single vertex \(a\) can excite this state at an energy cost of only~\(4\), no matter how large \(s\) is.
The interaction that it mediates is then not weak.
We therefore attach the qubit also to a vertex \(b\) on the other side.
Because the two sides point in opposite directions, the two transitions to this low level cancel, and every excitation that remains costs at least \(2s+4\).
Two external qubits \(i\) and \(j\) that are attached to the same pair \(a,b\) then feel a weak interaction \(-\eps\,\Pi^+_{ij}\), whose strength \(\eps\) is of order \(1/s\).
Finally, we delete the edge \(ab\) to avoid triangles.

\step{Step 2: reversing the sign.}
This interaction favors the triplet, whereas Quantum Max-Cut favors the singlet.
To reverse the sign, we encode every logical qubit in the ground space of a path on three vertices.
In this space, each end of the path carries \(2/3\) of the encoded spin, and the middle carries \(-1/3\) of it.
For two logical qubits \(u\) and \(v\), we let the external qubits \(i\) and \(j\) of Step~1 be an end of the path of \(u\) and the middle of the path of \(v\).
The exchange \(h_{ij}\) then acts on the encoded qubits as \(-\frac29h_{uv}\), and by~\eqref{eq:heis} the induced interaction becomes
\[
 -\eps\,\Pi^+_{ij}\ \longmapsto\ -\frac{3\eps}{4}\id+\frac{\eps}{18}h_{uv}.
\]
Up to a constant, this is the exchange between \(u\) and \(v\) that we want.

\step{Step 3: controlling the errors.}
For a lower bound on the energy, we compare each gadget with its predicted interaction through an operator inequality (Lemma~\ref{lem:gadget}).
Operator inequalities can be added, so it does not matter that gadgets share qubits.
The Projection Lemma of Kempe, Kitaev, and Regev~\cite[Lemma~1]{KKR} then confines every path to its ground space.
For an upper bound, we compute the energy of an explicit trial state (Lemma~\ref{lem:trial}).
For \(L\) gadgets the total error is of order \(L^2/s^2\), so the exchange of order \(1/s\) dominates once \(s\) is a large multiple of \(L^2\).

\paragraph{Related work.}
Our gadget combines ingredients that have appeared separately.
Lieb and Mattis solved the Heisenberg model on the complete bipartite graph~\cite{LM}, which Cubitt and Montanaro also used in their classification~\cite[Lemma~29 and Appendix~E]{CM}.
Piddock and Montanaro controlled the sign of a simulated exchange with strongly coupled singlets~\cite[Section~2.4]{PM}.
Cao and Nagaj obtained large excitation energies from many weak couplings~\cite{CN}, an idea that Hecker adapted~\cite{Hecker}.
In contrast, \(K_{s,s}\) keeps an excitation of constant energy, and we use symmetry to make it unreachable.
For uniform interactions, Schuch and Verstraete proved \(\QMA\)-hardness of the Heisenberg model in local magnetic fields~\cite{SV}, and Childs, Gosset, and Webb that of the XY model at fixed magnetization~\cite{CGW}.
On unweighted graphs, Kallaugher et al.\ proved that deciding the best product-state value is NP-complete~\cite[Corollary~6]{KPTWY}.

\paragraph{Organization of the paper.}
Section~\ref{sec:graph} constructs the simple graph and states our energy estimate, Proposition~\ref{prop:simulation}.
Section~\ref{sec:spin} contains the spin calculations, Section~\ref{sec:one} analyzes a single gadget, and Section~\ref{sec:many} combines all gadgets.
Section~\ref{sec:reduction} proves Theorem~\ref{thm:main}, and Section~\ref{sec:end} lists open problems.

\section{Replacing parallel edges by a simple graph}\label{sec:graph}

Let \(\M\) be a multigraph without loops on \(n\) vertices.
We count its edges with multiplicity and call them \emph{edge occurrences}.
Let \(L\ge1\) be their number, and let the \(\ell\)-th occurrence join \(u_\ell\) and \(v_\ell\).
The Hamiltonian of \(\M\) is
\[
 H_{\M}=\sum_{\ell=1}^L h_{u_\ell v_\ell}.
\]
For every integer \(s\ge2\), we now build a simple graph \(G_s(\M)\).
For large \(s\), its ground-state energy determines that of \(H_{\M}\), and \(s\) controls the accuracy.
The construction has three steps (Figure~\ref{fig:graph}).
\pagebreak[2]
\begin{enumerate}
\item Replace every vertex of \(\M\) by a path on three vertices.
\item For every edge occurrence \(uv\), add a new copy of \(K_{s,s}\) with sides \(A\) and \(B\).
Mark a vertex \(a\in A\) and a vertex \(b\in B\), and delete the edge \(ab\).
We call the resulting graph a \emph{mediator}.
\item Let \(i\) be an end of the path of \(u\), and let \(j\) be the middle of the path of \(v\).
We call \(i\) and \(j\) the \emph{terminals} of the mediator.
Join both terminals to both marked vertices by the four \emph{attachment edges} \(ia,ib,ja,jb\).
\end{enumerate}
Either endpoint of an occurrence may play the role of \(u\), and mediators may share terminals.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round,line join=round,
  edge/.style={line width=.7pt},
  mediator edge/.style={line width=.4pt,draw=black!45},
  attachment/.style={line width=1.05pt,draw=blue},
  attachment pair/.style={line cap=butt,draw=blue,double=white,double distance=1.4pt,line width=.8pt},
  dot/.style={circle,draw=black,line width=.7pt,minimum size=5.8pt,inner sep=0pt},
  black vertex/.style={dot,fill=black},
  white vertex/.style={dot,fill=white},
  marked vertex/.style={dot,draw=blue,fill=blue},
  logical/.style={circle,draw=black,line width=.7pt,minimum size=13.5pt,inner sep=0pt},
  mediator/.style={draw=black!65,fill=white,line width=.6pt,rounded corners=2.5pt,minimum size=14pt,inner sep=2pt},
  path background/.style={fill=black!9,rounded corners=5.5pt}]
  \node[logical] (U) at (0,0) {\(u\)};
  \node[logical] (V) at (1.25,0) {\(v\)};
  \node[logical] (W) at (2.5,0) {\(w\)};
  \draw[edge] (U) to[bend left=28] node[above=-1pt,font=\footnotesize] {1} (V);
  \draw[edge] (U) to[bend right=28] node[below=-1pt,font=\footnotesize] {2} (V);
  \draw[edge] (V) to node[above=-1pt,font=\footnotesize] {3} (W);
  \draw[-{Stealth[length=2mm]},line width=.7pt] (3.08,0)--(3.73,0);
  \foreach \u/\x in {u/4.4,v/6.55,w/8.7}{
    \fill[path background] (\x-.21,-1.17) rectangle (\x+.21,1.17);
    \coordinate (\u t) at (\x,.93);
    \coordinate (\u m) at (\x,0);
    \coordinate (\u b) at (\x,-.93);
    \node at (\x,-1.43) {\(\u\)};
  }
  \coordinate (M1) at (5.475,1.0);
  \coordinate (M2) at (5.475,-.08);
  \coordinate (M3) at (7.625,.465);
  \foreach \i/\m/\j in {ut/M1/vm,ut/M2/vm,vt/M3/wm}{
    \draw[attachment pair] (\i)--(\m);
    \draw[attachment pair] (\m)--(\j);
  }
  \foreach \m in {1,2,3}{\node[mediator] at (M\m) {\m};}
  \foreach \u in {u,v,w}{
    \draw[edge] (\u t)--(\u m)--(\u b);
    \node[black vertex] at (\u t) {};
    \node[white vertex] at (\u m) {};
    \node[black vertex] at (\u b) {};
  }
  \node[anchor=base] at (4.35,-2.2) {\textbf{(a)} The multigraph \(2uv+vw\) and its simple graph};
  \begin{scope}[xshift=12.75cm]
    \coordinate (i) at (-2.25,0);
    \coordinate (j) at (2.25,0);
    \coordinate (a) at (0,1.32);
    \coordinate (b) at (0,-1.32);
    \fill[path background] (-2.46,-1.54) rectangle (-2.04,.24);
    \fill[path background] (2.04,-.89) rectangle (2.46,.89);
    \foreach \x in {-.99,-.33,.33,.99}{
      \draw[mediator edge] (a)--(\x,.49) (b)--(\x,-.49);
      \foreach \y in {-.99,-.33,.33,.99}{\draw[mediator edge] (\x,.49)--(\y,-.49);}
    }
    \draw[line width=.9pt,dash pattern=on 0pt off 2.5pt] (a)--(b);
    \draw[attachment] (i)--(a)--(j)--(b)--cycle;
    \draw[edge] (i)--(-2.25,-1.3) (2.25,.65)--(2.25,-.65);
    \foreach \x in {-.99,-.33,.33,.99}{
      \node[white vertex] at (\x,.49) {};
      \node[black vertex] at (\x,-.49) {};
    }
    \node[black vertex] at (i) {};
    \node[white vertex] at (-2.25,-.65) {};
    \node[black vertex] at (-2.25,-1.3) {};
    \node[black vertex] at (2.25,.65) {};
    \node[white vertex] at (j) {};
    \node[black vertex] at (2.25,-.65) {};
    \node[marked vertex] at (a) {};
    \node[marked vertex] at (b) {};
    \node[above=2pt] at (a) {\(a\)};
    \node[below=2pt] at (b) {\(b\)};
    \node[left=4pt] at (i) {\(i\)};
    \node[right=4pt] at (j) {\(j\)};
    \node at (-2.25,-1.78) {\(u\)};
    \node at (2.25,-1.15) {\(v\)};
    \node[anchor=base] at (0,-2.2) {\textbf{(b)} One mediator for \(s=5\)};
  \end{scope}
\end{tikzpicture}
\caption{From a multigraph to a simple graph.
(a)~Every vertex becomes a path on three vertices, and every edge occurrence becomes a mediator with the same number.
Each double line stands for two attachment edges.
(b)~A mediator for \(s=5\) with its terminals \(i\) and \(j\).
The black vertices in the middle form \(A\setminus\{a\}\), and the white ones form \(B\setminus\{b\}\).
Attachment edges are blue, and the deleted edge \(ab\) is dotted.}
\label{fig:graph}
\end{figure}

\begin{lemma}[Graph properties]\label{lem:graph}
For every integer \(s\ge2\) and \(L\ge1\), \(G_s(\M)\) is a simple, triangle-free, non-bipartite, three-colorable graph with
\begin{equation}\label{eq:size}
 N=3n+2sL,\qquad |E|=2n+(s^2+3)L.
\end{equation}
\end{lemma}

\begin{proof}
The paths have \(3n\) vertices and \(2n\) edges in total.
Each mediator has \(2s\) vertices and \(s^2-1\) edges, and four more edges attach it to its terminals.
This gives~\eqref{eq:size}.
The graph is simple, because the terminals of a mediator lie on different paths and every mediator has its own marked vertices.

\step{No triangles.}
Without the attachment edges, the graph is a disjoint union of bipartite graphs.
A triangle would therefore contain an attachment edge, and hence a marked vertex, say \(a\).
The neighbors of \(a\) are its two terminals and the unmarked vertices of \(B\).
No two of them are adjacent, so \(a\) lies in no triangle.
The same argument applies to \(b\).

\step{Three colors.}
Color the ends of all paths and the unmarked vertices of \(A\) black, the middles of all paths and the unmarked vertices of \(B\) white, and all marked vertices blue, as in Figure~\ref{fig:graph}(b).
This coloring is proper.
Two colors do not suffice: for unmarked vertices \(a'\in A\) and \(b'\in B\), the vertices \(i,a,b',a',b\) form a cycle of length five.
\end{proof}

The next proposition states that the ground-state energy of the simple graph determines that of \(\M\), up to a known shift \(\xi\), a known scale \(\gamma\), and a small error.
We prove it in Section~\ref{sec:many}.

\begin{proposition}[Energy estimate]\label{prop:simulation}
Let \(\M\) be a loopless multigraph on \(n\) vertices with \(L\ge1\) edge occurrences.
For every integer \(s\ge\max(100,4L)\) and every choice of terminals in \(G_s(\M)\),
\begin{equation}\label{eq:simulation}
 \left|\Emin(H_{G_s(\M)})-\bigl(\xi+\gamma\,\Emin(H_{\M})\bigr)\right|
 \le \frac{62L+3L^2}{s^2},
\end{equation}
where
\begin{equation}\label{eq:constants}
 \gamma=\frac{8(s-1)}{27s(s+2)},\qquad
 \xi=-4n+Lc_s,\qquad
 c_s=-s(s+2)+1+\frac1s+\frac1{s^3}-\frac{4(s-1)}{s(s+2)}.
\end{equation}
\end{proposition}

The shift \(\xi\) collects the energy \(-4\) of each path and a constant \(c_s\) for each mediator.
The scale \(\gamma\approx8/(27s)\) is the strength of the induced exchange.
The first term of the error adds up the errors of the individual gadgets, and the second term is the cost of confining the paths to their ground spaces.
For a concrete instance, take the multigraph in Figure~\ref{fig:graph}(a), which has three vertices and three edge occurrences.
The choice \(s=868L+42L^2\) made in Section~\ref{sec:reduction} gives \(s=2{,}982\), and the simple graph has \(17{,}901\) vertices.

\section{Two spin calculations}\label{sec:spin}

The proof rests on two exact calculations.
The first shows how the spin of a path is distributed over its three vertices, and the second shows which excited states of the mediator a terminal can reach.
We use the following conventions.
The spin of a qubit is \(\sig/2\).
For a vector \(\mathbf X=(X^x,X^y,X^z)\) of operators, \(\mathbf X^2\) denotes the sum of the squares of its components.
A system of spin \(S\) has squared spin \(S(S+1)\).
Two spins \(S_1\) and \(S_2\) combine to each of the total spins \(|S_1-S_2|,\,|S_1-S_2|+1,\,\dots,\,S_1+S_2\) exactly once.
We omit identity factors on qubits on which an operator does not act.

\subsection{The three-vertex path}

\begin{lemma}[Opposite polarizations on a path]\label{lem:path}
The Hamiltonian \(H_{\rm path}=h_{12}+h_{23}\) has energies \(-4,0,2\) with multiplicities \(2,2,4\).
There is an isometry \(U\) from one qubit onto its ground space such that
\begin{equation}\label{eq:path}
 U^\dagger\sig_1U=U^\dagger\sig_3U=\tfrac23\,\sig
 \qquad\text{and}\qquad
 U^\dagger\sig_2U=-\tfrac13\,\sig .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Energies.}\enspace
Let \(\mathbf T=(\sig_1+\sig_3)/2\) be the spin of the two ends, and let \(\mathbf F=\mathbf T+\sig_2/2\) be the total spin.
Expanding \(\mathbf F^2\) gives
\[
 H_{\rm path}=2\bigl(\mathbf F^2-\mathbf T^2-\tfrac34\bigr).
\]
The two ends have spin \(T=1\) or \(T=0\).
Adding the middle qubit leaves three cases:
\[
 (T,F)=(1,\tfrac12):\ \text{energy } {-4},\qquad
 (T,F)=(0,\tfrac12):\ \text{energy } 0,\qquad
 (T,F)=(1,\tfrac32):\ \text{energy } 2 .
\]
Their multiplicities \(2F+1\) are \(2\), \(2\), and \(4\).

\step{Polarizations.}
We define \(U\) by
\[
 U\ket0=\frac{2\ket{010}-\ket{100}-\ket{001}}{\sqrt6},
 \qquad
 U\ket1=\frac{\ket{110}+\ket{011}-2\ket{101}}{\sqrt6}.
\]
Both states are symmetric in the two ends and orthogonal to the states of total spin \(3/2\), so they span the ground space.
The lowering operator of the total spin maps the first state to the second.
They therefore transform under rotations like the two states of a single qubit.
By the Wigner--Eckart theorem, \(U^\dagger\sig_kU\) is then a multiple of \(\sig\) for each \(k\).
We read off the multiple from the expectation value of \(Z_k\) in the state \(U\ket0\), whose three terms have probabilities \(4/6\), \(1/6\), and \(1/6\):
\[
 \langle Z_1\rangle=\langle Z_3\rangle=\frac{4-1+1}{6}=\frac23,
 \qquad
 \langle Z_2\rangle=\frac{-4+1+1}{6}=-\frac13 .\qedhere
\]
\end{proof}

We use a copy \(U_u\) of this isometry for the path of every vertex \(u\) of \(\M\), and we write \(\mathcal U=\bigotimes_uU_u\).
The range of \(\mathcal U\) is the \emph{code space}.
Let \(i\) be an end of the path of \(u\), and let \(j\) be the middle of the path of \(v\).
These paths are different, so the two factors in~\eqref{eq:path} multiply, and with~\eqref{eq:heis} we get
\begin{equation}\label{eq:flip}
 \mathcal U^\dagger h_{ij}\,\mathcal U=-\frac29\,h_{uv},
 \qquad
 \mathcal U^\dagger \Pi^+_{ij}\,\mathcal U=\frac34\,\id-\frac1{18}\,h_{uv}.
\end{equation}

\subsection{The complete bipartite mediator}

We first keep the marked edge \(ab\) and study \(K_{s,s}\) itself.
Let
\[
 \mathbf S_A=\frac12\sum_{x\in A}\sig_x,\qquad
 \mathbf S_B=\frac12\sum_{y\in B}\sig_y,\qquad
 \J=\mathbf S_A+\mathbf S_B
\]
be the spins of the two sides and the total spin.
We write the Hamiltonian of \(K_{s,s}\) in terms of these spins and shift it by a constant:
\[
 \sum_{x\in A,\;y\in B}h_{xy}
 =4\,\mathbf S_A\cdot\mathbf S_B
 =2\bigl(\J^2-\mathbf S_A^2-\mathbf S_B^2\bigr),
 \qquad
 D=4\,\mathbf S_A\cdot\mathbf S_B+s(s+2).
\]
The energy is smallest when both sides have maximal spin \(s/2\) and the total spin is zero.
Exactly one state \(\ket\Omega\) has these spins.
Its energy is \(-s(s+2)\), so \(D\ge0\), and \(D\) vanishes only on \(\ket\Omega\).

\paragraph{Excited states.}
Consider a state in which the two sides have lost \(r\) and \(t\) units of spin.
Their spins are then \(s/2-r\) and \(s/2-t\), with integers \(0\le r,t\le s/2\), and we write \(J\) for the total spin.
Inserting the three squared spins shows that this is an eigenstate of \(D\) with eigenvalue
\begin{equation}\label{eq:spectrum}
 2J(J+1)+2r(s+1-r)+2t(s+1-t).
\end{equation}
If \(r=t=0\), both sides have maximal spin.
We call the space of these states the \emph{tower}, and we write \(\tow\) for the projector onto it.
On the tower \(D=2\J^2\), so its energies are \(0,4,12,\dots\), independently of \(s\).
All other states have energy at least \(2s\), because \(k(s+1-k)\ge s\) for \(1\le k\le s/2\).

\paragraph{Two perturbations.}
The rest of the construction perturbs the mediator in two ways.
A terminal that is attached to both marked vertices couples to the operator \(\q\), and the deletion of \(ab\) adds \(-h_{ab}=-\eta+R\) to the Hamiltonian, where
\[
 \q=\sig_a+\sig_b,\qquad
 R=\eta-h_{ab},\qquad
 \eta=\bra\Omega h_{ab}\ket\Omega=-\frac{s+2}{s}.
\]
The value of \(\eta\) follows by symmetry, because all \(s^2\) edges of \(K_{s,s}\) contribute equally to the energy \(-s(s+2)\).
The constant \(-\eta\) only shifts the energy, so \(R\) is the part of the deletion that can excite \(\ket\Omega\).
We treat the missing edge as a perturbation, and by the ground state of a mediator we always mean \(\ket\Omega\).
We delete \(ab\) only to avoid triangles.
If the edge is kept, the same argument works with \(R=0\) and slightly different constants.
The next lemma shows that \(\q\) and \(R\) lead from \(\ket\Omega\) directly to states of energy at least \(2s+4\).
They skip the level of energy \(4\) in the tower, which a terminal attached to \(a\) alone would reach.

\begin{lemma}[Excitations at the marked vertices]\label{lem:levels}
The following holds for every integer \(s\ge2\) and all \(\alpha,\beta\in\{x,y,z\}\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Within the tower, \(\q\) and \(R\) act as
\begin{equation}\label{eq:tower}
 \tow\q\tow=\frac2s\,\J\tow,\qquad
 \tow R\tow=-\frac2{s^2}\,\J^2\tow .
\end{equation}
In particular, \(q^\alpha\ket\Omega\) and \(R\ket\Omega\) are orthogonal to the tower.
\item These two vectors are eigenvectors of \(D\):
\begin{equation}\label{eq:levels}
 D\,q^\alpha\ket\Omega=\Delta\,q^\alpha\ket\Omega,\qquad
 D\,R\ket\Omega=4s\,R\ket\Omega,\qquad
 \Delta=2s+4 .
\end{equation}
\item Their inner products are
\begin{equation}\label{eq:moments}
\begin{gathered}
 \bra\Omega q^\alpha q^\beta\ket\Omega=d_s\,\delta_{\alpha\beta},\qquad
 \bra\Omega R^2\ket\Omega=v_s,\qquad
 \bra\Omega R\,q^\alpha\ket\Omega=0,\\
 \text{where}\qquad
 d_s=\frac{4(s-1)}{3s}\qquad\text{and}\qquad v_s=4-\frac4{s^2}.
\end{gathered}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)}\enspace
States in the tower are symmetric under permutations of \(A\) and of \(B\).
Within the tower we may therefore replace \(\sig_a\) and \(\sig_b\) by their averages \(2\mathbf S_A/s\) and \(2\mathbf S_B/s\), whose sum is \(2\J/s\).
In the same way we may replace \(h_{ab}\) by its average over all \(s^2\) edges.
Since \(D=2\J^2\) on the tower, this average is
\[
 \frac{4\,\mathbf S_A\cdot\mathbf S_B}{s^2}=\frac{2\J^2-s(s+2)}{s^2}=\frac{2}{s^2}\,\J^2+\eta ,
\]
and subtracting it from \(\eta\) gives the formula for \(R\).
Both operators annihilate \(\ket\Omega\), because \(\J\ket\Omega=0\).

\step{(b)}
An operator on the single vertex \(a\) leaves the other \(s-1\) spins of \(A\) in a symmetric state, which has spin \((s-1)/2\).
Together with \(a\), side \(A\) then has spin \(s/2\) or \(s/2-1\), so \(r\le1\).
Likewise \(t\le1\) for an operator on \(b\).

The vector \(q^\alpha\ket\Omega\) has total spin \(J=1\), because \(\ket\Omega\) has total spin zero and \(\q\) is a vector operator.
Each of its two summands changes only one side, and by (a) there is no component with \(r=t=0\).
Hence exactly one of \(r\) and \(t\) equals \(1\), and~\eqref{eq:spectrum} gives the energy \(4+2s=\Delta\).

The vector \(R\ket\Omega\) has total spin \(J=0\), because \(R\) is rotation invariant.
The two sides then have equal spins, so \(r=t\), and (a) excludes \(r=t=0\).
This leaves \(r=t=1\), and~\eqref{eq:spectrum} gives the energy \(4s\).

\step{(c)}
The vectors \(R\ket\Omega\) and \(q^\alpha\ket\Omega\) are orthogonal because their total spins differ.
By rotation invariance, \(\bra\Omega q^\alpha q^\beta\ket\Omega\) is a multiple of \(\delta_{\alpha\beta}\).
The identity \(\q^2=6+2h_{ab}\) determines the multiple:
\[
 3d_s=\bra\Omega\q^2\ket\Omega=6+2\eta=\frac{4(s-1)}{s}.
\]
Finally, \(h_{ab}\) has eigenvalues \(-3\) and \(1\), so \(h_{ab}^2=3-2h_{ab}\) and
\[
 v_s=\bra\Omega h_{ab}^2\ket\Omega-\eta^2=3-2\eta-\eta^2=(1-\eta)(3+\eta)=4-\frac4{s^2}.\qedhere
\]
\end{proof}

\section{One gadget}\label{sec:one}

A \emph{gadget} consists of one mediator and its four attachment edges.
We now show that it acts on its terminals \(i,j\) almost like the weak interaction predicted by second-order perturbation theory.

Let \(\Sig=\sig_i+\sig_j\).
The four attachment edges add up to
\[
 W=h_{ia}+h_{ib}+h_{ja}+h_{jb}=\Sig\cdot\q .
\]
The gadget has all edges of \(K_{s,s}\) except \(ab\), and in addition the four attachment edges.
Its Hamiltonian is therefore
\begin{equation}\label{eq:gadget}
 4\,\mathbf S_A\cdot\mathbf S_B-h_{ab}+W=-s(s+2)-\eta+\G,
 \qquad
 \G=D+V,\qquad V=R+W .
\end{equation}
We treat \(D\) as the unperturbed Hamiltonian and \(V\) as the perturbation.

\pagebreak[3]
\paragraph{Second-order perturbation theory.}
Let \(\ket\phi\) be a normalized state of the terminals, possibly entangled with other qubits.
We put the mediator in its ground state, so that \(D\) annihilates the product state \(\ket\phi\ket\Omega\).
For an operator \(X\) on the terminals and the mediator, \(\bra\Omega X\ket\Omega\) is an operator on the terminals.
For example, \(\bra\Omega V\ket\Omega=0\) by Lemma~\ref{lem:levels}(a), so there is no energy shift at first order.

The first-order correction to \(\ket\phi\ket\Omega\) is the vector \(\ket\chi\) that solves \(D\ket\chi=-V\ket\phi\ket\Omega\) and is orthogonal to the ground states of \(D\).
Lemma~\ref{lem:levels}(b) gives it explicitly:
\begin{equation}\label{eq:chi}
 \ket\chi=-\left(\frac{R}{4s}+\frac{W}{\Delta}\right)\ket\phi\ket\Omega .
\end{equation}
The second-order energy defines an operator \(K\) on the terminals:
\begin{equation}\label{eq:K}
 \bra\phi\bra\Omega V\ket\chi=\bra\phi K\ket\phi,
 \qquad
 K=-\frac{v_s}{4s}\,\id-\eps\,\Pi^+_{ij},
 \qquad
 \eps=\frac{8d_s}{\Delta}=\frac{16(s-1)}{3s(s+2)} .
\end{equation}
To compute it, we insert~\eqref{eq:chi} and \(V=R+W\):
\[
 K=-\bra\Omega(R+W)\left(\frac R{4s}+\frac W\Delta\right)\ket\Omega
  =-\frac{\bra\Omega R^2\ket\Omega}{4s}-\frac{\bra\Omega W^2\ket\Omega}{\Delta} .
\]
The mixed terms vanish because \(\bra\Omega R\,q^\alpha\ket\Omega=0\).
By~\eqref{eq:moments}, the first numerator is \(v_s\), and the second is
\[
 \bra\Omega W^2\ket\Omega
 =\sum_{\alpha,\beta}\Sigma^\alpha\Sigma^\beta\,\bra\Omega q^\alpha q^\beta\ket\Omega
 =d_s\Sig^2=d_s(6+2h_{ij})=8d_s\,\Pi^+_{ij} .
\]

The first term of \(K\) is a constant, and it is the only effect of the deleted edge at this order.
The second term lowers the energy of the triplet by \(\eps\), which is the weak interaction that we want.

\paragraph{Norm bounds.}
We need bounds on \(V\), \(K\), and \(\ket\chi\).
The operator \(W\) is four times the scalar product of the spins of the pairs \(ij\) and \(ab\), and each of these spins is \(0\) or \(1\).
If one of them is \(0\), then \(W=0\).
If both are \(1\) and combine to total spin \(F\in\{0,1,2\}\), then \(W=2F(F+1)-8\), which is \(-8\), \(-4\), or \(4\).
This leaves two cases:
\[
\begin{aligned}
 &\text{\(ab\) is a singlet:} &-h_{ab}&=3, &W&=0,\\
 &\text{\(ab\) is a triplet:} \quad&-h_{ab}&=-1,\quad &W&\in\{-8,-4,0,4\}.
\end{aligned}
\]
Hence \(W-h_{ab}\) lies between \(-9\) and \(3\).
Adding \(\eta=-1-2/s\) gives
\begin{equation}\label{eq:Vspec}
 -\left(10+\frac2s\right)\id\ \le\ V\ \le\ \left(2-\frac2s\right)\id,
 \qquad\text{so}\qquad
 \left\lVert V+\left(4+\frac2s\right)\id\right\rVert=6 .
\end{equation}
For \(K\) and \(\ket\chi\) we use \(v_s<4\), \(d_s<4/3\), and \(\Delta>2s\).
Together with~\eqref{eq:moments} they give
\begin{equation}\label{eq:norms}
 \norm K=\frac{v_s}{4s}+\eps<\frac{19}{3s},
 \qquad
 \norm\chi^2\le\frac{v_s}{16s^2}+\frac{8d_s}{\Delta^2}<\frac3{s^2}.
\end{equation}

\paragraph{A lower bound on the gadget.}
Perturbation theory is only a heuristic.
We turn it into an operator inequality by eliminating the excited states of the mediator.
The tool is an elementary bound.

\begin{lemma}[Schur complement lower bound]\label{lem:schur}
Let \(P\) and \(Q=\id-P\) be orthogonal projectors, and let \(H\) be Hermitian.
Suppose that \(QHQ\ge\Lambda\), where \(\Lambda=Q\Lambda Q\) is positive definite on the range of \(Q\).
Then
\[
 H\ \ge\ PHP-PHQ\,\Lambda^{-1}\,QHP ,
\]
where \(\Lambda^{-1}\) is the inverse on the range of \(Q\).
\end{lemma}

\begin{proof}
With \(X=\Lambda^{-1/2}\,QHP+\Lambda^{1/2}\), the difference of the two sides is \((QHQ-\Lambda)+X^\dagger X\ge0\).
\end{proof}

\begin{lemma}[Single-gadget lower bound]\label{lem:gadget}
For every integer \(s\ge100\), on the terminals and mediator of one gadget,
\begin{equation}\label{eq:op}
 \G\ \ge\ K\otimes\id-\frac{62}{s^2}\,\id .
\end{equation}
\end{lemma}

\begin{proof}
We split the space of the mediator into the ground state, the excited part of the tower, and the rest:
\[
 P_0=\ket\Omega\bra\Omega,\qquad P_1=\tow-P_0,\qquad P_2=\id-\tow .
\]

\step{Step 1: the excited states.}
Outside the tower \(D\) is at least \(2s\), so we can afford to give away a constant amount of energy there.
We give away \(20\).
This pays for \(V\) outside the tower and for its coupling to the tower, and it leaves the excited tower with energy at least \(\frac1{10}\):
\begin{equation}\label{eq:stepone}
 Q\,\G\,Q\ \ge\ \tfrac1{10}P_1+P_2(D-20)P_2,
 \qquad Q=P_1+P_2 .
\end{equation}
By~\eqref{eq:tower}, the restriction of \(\G\) to the tower is
\[
 \tow\G\tow=\left[2\left(1-\frac1{s^2}\right)\J^2+\frac2s\,\Sig\cdot\J\right]\tow .
\]
The spin \(\Sig/2\) of the two terminals is at most \(1\), so completing the square gives
\[
 \Sig\cdot\J=\left(\frac{\Sig}2+\J\right)^{\!2}-\frac{\Sig^2}4-\J^2\ \ge\ -2-\J^2 .
\]
On the excited tower \(\J^2\ge2\), and for \(s\ge100\) we conclude that
\[
 P_1\G P_1\ \ge\ \left[2\left(1-\frac1s-\frac1{s^2}\right)\J^2-\frac4s\right]P_1
 \ \ge\ \left(4-\frac8s-\frac4{s^2}\right)P_1\ \ge\ 3.9\,P_1 .
\]
Outside the tower we use \(V\ge-10.02\,\id\), which follows from~\eqref{eq:Vspec}.
The operator \(D\) does not couple the two parts, so it remains to bound \(P_1VP_2\).
This coupling does not change if we add a multiple of the identity to \(V\), so its norm is at most \(6\) by~\eqref{eq:Vspec}.
For vectors \(\ket y\) and \(\ket z\) in the ranges of \(P_1\) and \(P_2\), the three bounds give
\[
 \bra{y+z}\G\ket{y+z}\ \ge\ 3.9\,\norm y^2+\bra z(D-10.02)\ket z-12\,\norm y\norm z .
\]
Since \(3.8\cdot9.5>6^2\), the last term is at least \(-3.8\,\norm y^2-9.5\,\norm z^2\).
This proves~\eqref{eq:stepone}, because \(3.9-3.8=\frac1{10}\) and \(10.02+9.5<20\).

\step{Step 2: the ground state.}
Outside the tower \(D\ge2s\), so the right-hand side of~\eqref{eq:stepone} is positive definite on the range of \(Q\).
We apply Lemma~\ref{lem:schur} with \(P=P_0\).
The term \(P_0\G P_0\) vanishes, because \(D\) and \(V\) have expectation zero in \(\ket\Omega\).
By~\eqref{eq:tower}, \(V\) couples \(\ket\Omega\) only to states outside the tower, so
\[
 \G\ \ge\ -P_0V(D-20)^{-1}VP_0=\widetilde K\otimes\ket\Omega\bra\Omega .
\]
The operator \(\widetilde K\) is computed exactly like \(K\), except that the energies \(4s\) and \(\Delta\) are lowered by \(20\):
\[
 \widetilde K=-\frac{v_s}{4s-20}\,\id-\frac{8d_s}{\Delta-20}\,\Pi^+_{ij} .
\]
Since \(\widetilde K\le0\), we may replace \(\ket\Omega\bra\Omega\) by the identity, and hence \(\G\ge \widetilde K\otimes\id\).

\step{Step 3: comparison with \(K\).}
Subtracting \(\widetilde K\) from \(K\) and using \(v_s<4\), we get
\[
 K-\widetilde K
 =\frac{20\,v_s}{4s(4s-20)}\,\id+\frac{160\,d_s}{\Delta(\Delta-20)}\,\Pi^+_{ij}
 \ \le\ \frac1{s^2}\left[\frac{5s}{s-5}+\frac{160\,s(s-1)}{3(s+2)(s-8)}\right]\id .
\]
Both fractions decrease with \(s\), and at \(s=100\) their sum is less than \(62\).
This proves~\eqref{eq:op}.
\end{proof}

\section{Ground-state energy of the full graph}\label{sec:many}

We now combine the \(L\) gadgets and prove Proposition~\ref{prop:simulation}.
The index \(\ell=1,\dots,L\) runs over the edge occurrences of \(\M\), and a subscript \(\ell\) marks the operators and the mediator of the \(\ell\)-th gadget.

\paragraph{The comparison.}
We compare two Hamiltonians.
In the first, every gadget appears in full.
In the second, every gadget is replaced by the predicted interaction between its terminals:
\[
 H'=H_{\rm paths}+\sum_{\ell=1}^L\G_\ell,
 \qquad
 H_{\rm eff}=H_{\rm paths}+\sum_{\ell=1}^LK_\ell,
 \qquad
 H_{\rm paths}=\sum_u\bigl(H_{{\rm path},u}+4\bigr).
\]
By Lemma~\ref{lem:path}, each summand of \(H_{\rm paths}\) has eigenvalues \(0,4,6\).
Hence \(H_{\rm paths}\) vanishes on the code space and is at least \(4\) on its orthogonal complement.

Up to constants, \(H'\) is the Hamiltonian of the simple graph, and \(H_{\rm eff}\) acts on the code space as a multiple of the Hamiltonian of \(\M\).
Indeed, \eqref{eq:gadget}, \eqref{eq:flip}, and~\eqref{eq:K} give
\begin{align}
 H_{G_s(\M)}&=H'-4n-L\bigl(s(s+2)+\eta\bigr),\label{eq:full}\\
 \mathcal U^\dagger H_{\rm eff}\,\mathcal U
 &=\gamma H_{\M}-L\left(\frac{v_s}{4s}+\frac{3\eps}4\right)\id,
 \qquad \gamma=\frac{\eps}{18}.\label{eq:code}
\end{align}
Let \(E_{\rm code}\) be the smallest eigenvalue of \(\mathcal U^\dagger H_{\rm eff}\,\mathcal U\).
For each gadget, the constants in~\eqref{eq:full} and~\eqref{eq:code} add up to
\[
 -s(s+2)-\eta-\frac{v_s}{4s}-\frac{3\eps}4
 =-s(s+2)+\left(1+\frac2s\right)-\left(\frac1s-\frac1{s^3}\right)-\frac{4(s-1)}{s(s+2)}
 =c_s .
\]
Together with the energy \(-4n\) of the paths, this is the shift \(\xi\) in~\eqref{eq:constants}, and therefore
\begin{equation}\label{eq:reduced}
 \Emin(H_{G_s(\M)})-\bigl(\xi+\gamma\,\Emin(H_{\M})\bigr)=\Emin(H')-E_{\rm code}.
\end{equation}
We now bound the right-hand side from below and from above.

\paragraph{Lower bound.}
Lemma~\ref{lem:gadget} holds for every gadget, and it remains true when we include the other qubits.
Adding the \(L\) inequalities gives
\begin{equation}\label{eq:sum}
 H'\ \ge\ H_{\rm eff}-\frac{62L}{s^2}\,\id .
\end{equation}
This step eliminates all mediators at once, even if they share terminals.

It remains to confine the paths to the code space.
For this we use the Projection Lemma~\cite[Lemma~1]{KKR}.
Suppose that a Hermitian operator \(H_2\) vanishes on a subspace \(\mathcal S\) and is at least \(\mu>2\norm{H_1}\) on its orthogonal complement.
Then
\[
 \Emin(H_1+H_2)\ \ge\ \Emin\bigl(H_1|_{\mathcal S}\bigr)-\frac{\norm{H_1}^2}{\mu-2\norm{H_1}} .
\]
We apply it with \(H_2=H_{\rm paths}\) and \(\mu=4\), and \(\mathcal S\) is the code space.
For \(H_1\) we take the sum of the interactions \(K_\ell\), but we first add a constant that makes its norm small:
\[
 H_1=\sum_{\ell=1}^L\left(K_\ell+\left(\frac{v_s}{4s}+\frac\eps2\right)\id\right)
 =\frac\eps2\sum_{\ell=1}^L\bigl(\id-2\Pi^+_{i_\ell j_\ell}\bigr).
\]
Each summand on the right has eigenvalues \(\pm1\), and \(\eps<16/(3s)\).
With \(s\ge4L\) we get
\[
 \norm{H_1}\ \le\ \frac{\eps L}2\ \le\ \frac{8L}{3s}\ \le\ \frac23
 \qquad\text{and}\qquad
 \mu-2\norm{H_1}\ \ge\ \frac83 .
\]
The added constant shifts both sides of the Projection Lemma equally, so
\begin{equation}\label{eq:pathcost}
 \Emin(H_{\rm eff})\ \ge\ E_{\rm code}-\frac38\left(\frac{8L}{3s}\right)^{\!2}
 =E_{\rm code}-\frac{8L^2}{3s^2} .
\end{equation}

\paragraph{Upper bound.}
We now construct a trial state whose energy is close to \(E_{\rm code}\).

\begin{lemma}[Trial-state upper bound]\label{lem:trial}
For every integer \(s\ge2\) and \(L\ge1\),
\[
 \Emin(H')\ \le\ E_{\rm code}+\frac{42L}{s^2}+\frac{19L^2}{s^3}.
\]
\end{lemma}

\begin{proof}
Let \(\ket\phi=\mathcal U\ket{\psi_{\M}}\) be the encoding of a normalized ground state \(\ket{\psi_{\M}}\) of \(H_{\M}\).
We put every mediator in its ground state and add the first-order correction~\eqref{eq:chi} of every gadget:
\[
 \ket\Psi=\ket\Phi+\sum_{\ell=1}^L\ket{\chi_\ell},\qquad
 \ket\Phi=\ket\phi\otimes\ket{\Omega_1}\otimes\cdots\otimes\ket{\Omega_L},\qquad
 \ket{\chi_\ell}=-\left(\frac{R_\ell}{4s}+\frac{W_\ell}{\Delta}\right)\ket\Phi .
\]
By~\eqref{eq:norms}, \(\norm{\chi_\ell}^2<3/s^2\).
In \(\ket{\chi_\ell}\), mediator \(\ell\) is orthogonal to its ground state, and all other mediators are in their ground states.

\step{Energy of the trial state.}
We first apply \(H'=H_{\rm paths}+\sum_m(D_m+V_m)\) to \(\ket\Psi\).
The operators \(H_{\rm paths}\) and \(D_m\) annihilate \(\ket\Phi\), and \(D_m\) also annihilates \(\ket{\chi_\ell}\) for every \(\ell\ne m\).
The corrections were chosen such that \(D_\ell\ket{\chi_\ell}=-V_\ell\ket\Phi\), so the terms \(V_\ell\ket\Phi\) cancel.
This leaves
\[
 H'\ket\Psi=\sum_{\ell=1}^L\Bigl(H_{\rm paths}+\sum_{m=1}^LV_m\Bigr)\ket{\chi_\ell}.
\]
We now take the inner product with \(\ket\Psi\), and most terms vanish.
Every operator in this sum acts on at most one mediator.
In a term between \(\bra{\chi_k}\) and \(\ket{\chi_\ell}\) with \(k\ne\ell\), mediator \(k\) is excited only on the left and mediator \(\ell\) only on the right.
The operator misses at least one of these two mediators, which is then in orthogonal states on the two sides, so the term is zero.
For the same reason, \(\bra\Phi H_{\rm paths}\ket{\chi_\ell}=0\), and \(\bra\Phi V_m\ket{\chi_\ell}=0\) for \(m\ne\ell\).
In a term \(\bra{\chi_\ell}V_m\ket{\chi_\ell}\) with \(m\ne\ell\), mediator \(m\) is in its ground state on both sides, and the term vanishes because \(\bra\Omega V\ket\Omega=0\).
Only the following terms remain:
\[
 \bra\Psi H'\ket\Psi
 =\sum_{\ell=1}^L\bra\Phi V_\ell\ket{\chi_\ell}
 +\sum_{\ell=1}^L\bra{\chi_\ell}\bigl(H_{\rm paths}+V_\ell\bigr)\ket{\chi_\ell}.
\]
By~\eqref{eq:K}, the first sum is \(\sum_\ell\bra\phi K_\ell\ket\phi\).
It equals \(\bra\phi H_{\rm eff}\ket\phi=E_{\rm code}\), because \(H_{\rm paths}\) vanishes on \(\ket\phi\).

\step{Comparison with \(E_{\rm code}\).}
The terms of \(\ket\Psi\) are pairwise orthogonal, so \(\norm\Psi^2=1+\sum_\ell\norm{\chi_\ell}^2\).
Subtracting \(E_{\rm code}\norm\Psi^2\) from the energy therefore gives
\begin{align*}
 \bra\Psi(H'-E_{\rm code})\ket\Psi
 &=\sum_{\ell=1}^L\bra{\chi_\ell}\bigl(H_{\rm paths}+V_\ell-E_{\rm code}\bigr)\ket{\chi_\ell}\\
 &\le L\left(6+6+2+\frac{19L}{3s}\right)\frac3{s^2}
 =\frac{42L}{s^2}+\frac{19L^2}{s^3}.
\end{align*}
For the inequality, note that \(\ket{\chi_\ell}\) differs from \(\ket\Phi\) only on mediator \(\ell\) and on the two paths attached to it, and each of these paths contributes at most \(6\) to \(H_{\rm paths}\).
Moreover, \(V_\ell\le2\,\id\) by~\eqref{eq:Vspec}, and \(-E_{\rm code}\le19L/(3s)\) by~\eqref{eq:norms}.
Since \(\norm\Psi^2\ge1\), the variational principle proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:simulation}]
By~\eqref{eq:reduced}, we have to show that \(\Emin(H')-E_{\rm code}\) is within the error of~\eqref{eq:simulation}.
The lower bound follows from~\eqref{eq:sum} and~\eqref{eq:pathcost}, and the upper bound from Lemma~\ref{lem:trial} and \(s\ge4L\):
\begin{align*}
 \Emin(H')-E_{\rm code}&\ge-\frac{62L}{s^2}-\frac{8L^2}{3s^2}\ge-\frac{62L+3L^2}{s^2},\\
 \Emin(H')-E_{\rm code}&\le\frac{42L}{s^2}+\frac{19L^2}{s^3}\le\frac{47L}{s^2}.\qedhere
\end{align*}
\end{proof}

\section{Proof of the main theorem}\label{sec:reduction}

We first prove hardness in two steps: we round the weights to integers, and then we remove them with Proposition~\ref{prop:simulation}.
Membership in \(\QMA\) follows at the end.

\paragraph{The source problem.}
Piddock and Montanaro proved \(\QMA\)-hardness of the following problem~\cite[Theorem~2(i)]{PM}.
The input is a Hamiltonian on \(n\) qubits,
\[
 H_{\rm src}=\sum_ew_eh_e,\qquad 0\le w_e\le\operatorname{poly}(n),
\]
where \(e\) runs over \(m\) distinct pairs of qubits.
The input also contains thresholds \(a_0<b_0\) whose gap \(g=b_0-a_0\) is at least \(1/\operatorname{poly}(n)\).
All numbers are rational with polynomially many bits~\cite[Definitions~1 and~2]{CM}.
The task is to decide whether \(\Emin(H_{\rm src})\le a_0\) (YES) or \(\Emin(H_{\rm src})\ge b_0\) (NO).

\paragraph{From weights to multiplicities.}
Suppose that \(m\ge1\).
We multiply all weights by the integer \(\kappa=\lceil4m/g\rceil\) and round each \(\kappa w_e\) to the nearest integer \(k_e\), breaking ties downwards.
Let \(\M\) be the multigraph that contains \(k_e\) copies of every pair \(e\).
It has no loops, and its number \(L=\sum_ek_e\) of edge occurrences is polynomial in \(n\).
Rounding changes each of the \(m\) weights by at most \(1/2\), and \(\norm{h_e}=3\).
Hence \(H_{\M}\) differs from \(\kappa H_{\rm src}\) by at most \(3m/2\) in norm, and the two cases of the source problem become
\begin{equation}\label{eq:rounded}
\begin{aligned}
 \text{YES:}\quad&\Emin(H_{\M})\le\Eyes,\qquad &\Eyes&=\kappa a_0+\tfrac{3m}2,\\
 \text{NO:}\quad&\Emin(H_{\M})\ge\Eno, &\Eno&=\kappa b_0-\tfrac{3m}2 .
\end{aligned}
\end{equation}
Since \(\kappa g\ge4m\), the new thresholds satisfy
\[
 \Eno-\Eyes=\kappa g-3m\ \ge\ m\ \ge\ 1 .
\]

\paragraph{From multiplicities to a simple graph.}
Suppose that \(L\ge1\).
We construct \(G=G_s(\M)\) with
\[
 s=868L+42L^2,
 \qquad\text{for which}\qquad
 \frac{62L+3L^2}{s^2}=\frac1{14s}\ \le\ \frac\gamma4 .
\]
The last inequality holds because \(\gamma\ge2/(7s)\) for all \(s\ge82\).
To make the construction deterministic, we let the endpoint with the smaller label play the role of \(u\) and always use the first end of its path.
By Lemma~\ref{lem:graph}, \(G\) is simple and triangle-free, its size is polynomial in \(n\), and we obtain a proper three-coloring along with it.

Proposition~\ref{prop:simulation} applies because \(s\ge910\) and \(s\ge4L\), and its error is at most \(\gamma/4\).
From~\eqref{eq:rounded} we obtain bounds on the smallest eigenvalue of \(H_G\), and~\eqref{eq:qmc} translates them into thresholds:
\[
\begin{aligned}
 \text{YES:}\quad&\Emin(H_G)\le\xi+\gamma\left(\Eyes+\tfrac14\right),\qquad
 &\tyes&=\tfrac14\left[|E|-\xi-\gamma\left(\Eyes+\tfrac14\right)\right],\\
 \text{NO:}\quad&\Emin(H_G)\ge\xi+\gamma\left(\Eno-\tfrac14\right),
 &\tno&=\tfrac14\left[|E|-\xi-\gamma\left(\Eno-\tfrac14\right)\right].
\end{aligned}
\]
Low energies correspond to large values, so \(\OPT(G)\ge\tyes\) in the YES case and \(\OPT(G)\le\tno\) in the NO case.
Both thresholds are rational numbers with polynomially many bits.
Since \(\Eno-\Eyes\ge1\) and \(N>2s\), their gap satisfies
\[
 \tyes-\tno=\frac\gamma4\left(\Eno-\Eyes-\tfrac12\right)\ \ge\ \frac\gamma8\ \ge\ \frac1{28s}\ >\ \frac1{14N}.
\]

\paragraph{Trivial instances.}
If \(m=0\) or \(L=0\), then \(H_{\rm src}\) or \(H_{\M}\) is zero, and we decide the instance directly.
In the YES case we output a single edge, whose value is \(1\), and in the NO case two isolated vertices, whose value is \(0\).
The thresholds \(\tno=0\) and \(\tyes=1\) are correct for both, and a proper three-coloring is immediate.
This proves hardness.

\paragraph{Membership in QMA.}
If \(G\) has no edges, its value is zero and the verifier decides directly.
Otherwise we repeat the standard verifier for local Hamiltonians~\cite[Section~14]{KSV}.
The witness consists of polynomially many registers with \(N\) qubits each.

Let \(2^r\) be the smallest power of two that is at least \(|E|\).
For every register, the verifier draws one of \(2^r\) labels uniformly at random, where the first \(|E|\) labels stand for the edges.
The test of this register succeeds if the label is an edge and a measurement finds its two qubits in the singlet state.
By~\eqref{eq:qmc}, this happens with probability at most \(\OPT(G)/2^r\), whatever the outcomes on the other registers, and copies of an optimal state reach this probability on every register.

The verifier accepts if the fraction of successful tests is at least \((\tno+\tyes)/2^{r+1}\).
The probability \(\OPT(G)/2^r\) is at least \(\tyes/2^r\) in the YES case and at most \(\tno/2^r\) in the NO case.
Since \({2^r<2|E|<N^2}\), it differs from the acceptance threshold by more than \(1/(2p(N)N^2)\).
By Hoeffding's inequality, polynomially many registers suffice.
This proves Theorem~\ref{thm:main}.\hfill\qedsymbol

\section{Conclusions and open problems}\label{sec:end}

We have shown that unweighted Quantum Max-Cut is \(\QMA\)-complete at additive promise gap \(1/(14N)\), even on triangle-free graphs supplied with a proper three-coloring.
Our bounds control only the ground-state energy, not the excited states of the encoded Hamiltonian or the preparation of a ground state.
Numerical checks of the inequalities accompany the source, and the proofs do not depend on them.
Two structural questions remain open.
\begin{enumerate}[label=\textbf{\arabic*.}]
\item \emph{Bounded maximum degree.}
Does \(\QMA\)-hardness persist on graphs of bounded degree?
In our construction, every vertex of a mediator has degree \(s\) or \(s+1\).
The large excitation energy \(2s+4\) in~\eqref{eq:levels} comes directly from this degree.
\item \emph{Arbitrarily large odd girth.}
For a fixed odd number \(k\ge7\), does \(\QMA\)-hardness persist on three-colorable graphs without odd cycles shorter than \(k\)?
Without the edge \(ab\), a path of length three still joins \(a\) to \(b\), and each terminal closes it to a cycle of length five.
\end{enumerate}

\paragraph{Acknowledgements.}
The author thanks the Isaac Newton Institute for Mathematical Sciences, Cambridge, for support and hospitality during the programme \emph{Mathematics of many-body entanglement}, where work on this paper was undertaken.
This work was supported by EPSRC grant EP/Z000580/1.

\paragraph{Use of AI tools.}
This work was obtained with AI systems.
Specifically, 5.6~Sol produced the initial solution on 18 July 2026, and OpenAI Codex was used to obtain the three-spin encoding, the deleted-edge construction, and the calculations.
Astra~6.2, Astra~6.3, Claude~Opus~5.5, Claude~Opus~5.6, and Gemini~Neon~4 were used for proof simplification and exposition.


\begingroup
\footnotesize
\begin{thebibliography}{99}
\setlength{\itemsep}{0.5pt plus 0.5pt}
\bibitem{GJS}
M.~R.~Garey, D.~S.~Johnson and L.~Stockmeyer, \doi{10.1016/0304-3975(76)90059-1}{Some simplified NP-complete graph problems}, \emph{Theor.\ Comput.\ Sci.} \textbf{1}, 237--267 (1976).

\bibitem{GP}
S.~Gharibian and O.~Parekh, \doi{10.4230/LIPIcs.APPROX-RANDOM.2019.31}{Almost optimal classical approximation algorithms for a quantum generalization of Max-Cut}, \emph{APPROX/RANDOM 2019}, LIPIcs \textbf{145}, 31:1--31:17 (2019).

\bibitem{PM}
S.~Piddock and A.~Montanaro, The complexity of antiferromagnetic interactions and 2D lattices, \emph{Quantum Inf.\ Comput.} \textbf{17}, 636--672 (2017), \arxiv{1506.04014}.

\bibitem{Gharibian}
S.~Gharibian, \doi{10.1145/3639528.3639535}{The 7 faces of quantum NP}, \emph{ACM SIGACT News} \textbf{54}(4), 54--91 (2023), \arxiv{2310.18010}.

\bibitem{KKR}
J.~Kempe, A.~Kitaev and O.~Regev, The complexity of the local Hamiltonian problem, \emph{SIAM J.\ Comput.} \textbf{35}, 1070--1097 (2006), \arxiv{quant-ph/0406180}.

\bibitem{CM}
T.~Cubitt and A.~Montanaro, Complexity classification of local Hamiltonian problems, \emph{SIAM J.\ Comput.} \textbf{45}, 268--316 (2016), \arxiv{1311.3161}.

\bibitem{Piddock}
S.~Piddock, Quantum Max-Cut is NP hard to approximate, \arxiv{2510.07995} (2025).

\bibitem{RT}
C.~Rayudu and J.~Takahashi, Spectral gap of Lee--Yang Hamiltonians, \arxiv{2607.10765} (2026).

\bibitem{BGLW}
S.~Bravyi, D.~Gosset, Y.~Liu and B.~Wong, Efficient quantum algorithm for Heisenberg spin systems, \arxiv{2607.14401} (2026).

\bibitem{Hecker}
E.~Hecker, The complexity of single-interaction Hamiltonians, manuscript submitted to STOC 2027 (no.~151), November 2026.
The two-qubit result and question cited here appear only in this manuscript.
It was public in the temporary repository of STOC 2027 submissions, which has since been taken down.
The earlier preprint \arxiv{2609.39592v1} treats locality three.

\bibitem{LM}
E.~Lieb and D.~Mattis, Ordering energy levels of interacting spin systems, \emph{J.\ Math.\ Phys.} \textbf{3}, 749--751 (1962).

\bibitem{CN}
Y.~Cao and D.~Nagaj, Perturbative gadgets without strong interactions, \emph{Quantum Inf.\ Comput.} \textbf{15}, 1197--1222 (2015), \arxiv{1408.5881}.

\bibitem{SV}
N.~Schuch and F.~Verstraete, Computational complexity of interacting electrons and fundamental limitations of density functional theory, \emph{Nature Phys.} \textbf{5}, 732--735 (2009), \arxiv{0712.0483}.

\bibitem{CGW}
A.~M.~Childs, D.~Gosset and Z.~Webb, Complexity of the XY antiferromagnet at fixed magnetization, \emph{Quantum Inf.\ Comput.} \textbf{16}, 1--18 (2016), \arxiv{1503.07083}.

\bibitem{KPTWY}
J.~Kallaugher, O.~Parekh, K.~Thompson, Y.~Wang and J.~Yirka, \doi{10.4230/LIPIcs.ITCS.2025.63}{Complexity classification of product state problems for local Hamiltonians}, \emph{ITCS 2025}, LIPIcs \textbf{325}, 63:1--63:32 (2025).

\bibitem{KSV}
A.~Yu.~Kitaev, A.~H.~Shen and M.~N.~Vyalyi, \doi{10.1090/gsm/047}{Classical and quantum computation}, Graduate Studies in Mathematics \textbf{47}, American Mathematical Society (2002).
\end{thebibliography}
\endgroup
\end{document}